\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integer representatives on plane quartics},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Integer representatives on plane quartics}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a fixed finitely generated subring of
\(\Q(S)\) in which a single plane quartic with polynomial
input represents every computably enumerable relation
on a copy of the nonnegative integers.
The second coefficient at a cusp reads products of
exponents of a unit, while the third recovers the input.
Two further ring variables suffice on the specified
representatives.
In three and four variables we obtain rational varieties
with dense points for affirmative inputs and no points
for negative inputs.
The identifications made by the normalisation rule out
both a geometric product decomposition and nontrivial
additive group actions.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

How much of a Diophantine representation can be carried
by the singularity of a plane curve?
We give one quartic in two unknowns \(x,y\) with a
polynomial parameter \(z\). On ordinary integer inputs
the set of soluble instances over a suitable fixed ring
can be any prescribed computably enumerable set.
The formula also has a precise meaning for inputs that
are functions. Their values at a fixed divisor provide
representatives of integers.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} represented computably enumerable
sets by integer equations. Denef~\cite{DenefPoly}
studied Diophantine problems for polynomial rings using
Pell equations. Koymans and Pagano~\cite{KP22} established
undecidability over infinite rings finitely generated
over \(\Z\), with no prescribed arity in that assertion.
For ordinary integers Sun and Xie~\cite[Theorem~1.1]{SX}
give representations with five arbitrary integers, or
with three arbitrary integers and one nonnegative integer.
Our unknowns are functions, while all coefficients of
the defining polynomial are integers. The construction
uses the classical representation theorem alone.

The earlier cubic in the accompanying manuscript
\cite[Theorem~347.2]{Full56} uses \(2\cdot3^{12(e+1)}\)
as a coefficient on input \(e\). We change the ring
and read \(e\) directly. The extra degree allows the
coefficient of order three to vary while that of order
two continues to record multiplication.

\begin{definition}\label{def:quartic64}
Choose \(b\ge1\), put \(q:=73^b\), and let \(a_0,b_0\)
be the least nonnegative residues of \(9/5,81/5\)
modulo \(q\). Write
\[
 X:=a_0+qx,\qquad Y:=b_0+qy,\qquad c:=qz .
\]
With \(U\) an elimination variable and \(t:=U-2\), set
\begin{equation}\label{eq:quartic64}
 P(z,x,y):=\operatorname{Res}_U(t^4-YU,\ t^2(1+ct)-XU).
\end{equation}
The resultant means the determinant of multiplication
by the second polynomial modulo the monic first polynomial.
The definition commutes with specialisation, also at \(z=0\).
\end{definition}

\begin{restated}{th:quartic64}
Fix integral polynomials \(Q_j(n_1,\ldots,n_m)\)
of degree at most two, \(m\ge1\), and a prime \(p\).
For all number fields \(K\) of degree \(h\) satisfying
\[
          p\nmid h,\qquad (h\text{ odd}\quad\text{or}\quad 2^{4h}+5^h<73^b) ,
\]
there are effective rings and a surjection
\[
 \mathcal O_K\subset A_K\subset B_K:=\mathcal O_K[S,1/F(S)]
               \subset K(S),\qquad
 \pi:A_K\longrightarrow\mathcal O_K[1/(2q)].
\]
The data defining them are independent of the input.
The rings are finitely generated over \(\Z\) with constant
ring \(\mathcal O_K\) and fraction field \(K(S)\).
The normalisation of \(A_K\) is \(B_K\), and \(\pi\)
fixes the constants. For every \(z\in A_K\) there is an
effective bijection
\[
 \{n\in\Z^m:n_1=\pi(z),\ Q_j(n)=0\ \text{for all }j\}
       \ \longleftrightarrow\
 \{(x,y)\in A_K^2:P(z,x,y)=0\}.
\]
In particular the right side is empty if \(\pi(z)\notin\Z\).
At integer inputs all solutions lie in \(A_\Q^2\).
At each such input the curve is absolutely irreducible
of degree four with affine normalisation \(\mathbb G_m\).
It has a point over \(B_\Q\) and none over \(\mathcal O_K\).
\end{restated}

For example with \(n_2^2=n_1\), the inputs nine and
ten give respectively two points and no points, since
the possibilities for \(n_2\) at nine are \(3,-3\).
In Figure~\ref{fig:read64} write \(X_i\) for the coefficient
of \(J^i\) in the expansion at \(J=0\) used below.
The order-two term gives \(4n_1\) in its linear monomial.
At \(q=73,\ z=9\), the constant coefficient of order three
is \(1313/4\), so the last linear test reads
\(8(1313/4)+2=73\cdot36\).

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.6em,row sep=1.9em]
 {U-2} \arrow[r,"{J}"] &
 {L} \arrow[r,"{\text{square}}"] & {2X_2=L^2}\\
 {z} \arrow[r,"\pi"] &
 {\pi(z)} \arrow[r,"{\text{input}}"] &
 {[1]X_3=q\pi(z)/2-1/4}
\end{tikzcd}
\caption{The first arrow in the top row takes the
coefficient of \(J\). The ring imposes a linear relation
between the two entries on the right.}
\label{fig:read64}
\end{figure}

For the consequences we use one fixed quadratic system.
Write \(B(u,v)=(u+v)^2+u\), take an effective enumeration
\(W_i\) of the computably enumerable subsets of \(\mathbb N\)
and use the set \(C\) of Definition~\ref{def:tags64}.
Write \(D(w)\) for the existence of \(x,y\) with
\(P(w,x,y)=0\) in this ring.

\begin{restated}{th:model64}
In this fixed ring, the three predicates
\[
             D(5w),\qquad D(5w+1),\qquad D(5w+2)
\]
define the inverse images under \(\pi\) of
\(\{0\},\mathbb N,\Z\), respectively.
On representatives of integers the relation \(D(5(u-v))\)
gives equality of their images, and ordinary ring operations
induce integer addition and multiplication. On representatives
of nonnegative integers, every computably enumerable relation
of any fixed arity is defined by a single equation with integer
coefficients and just two further ring variables, of total
degree four in those two variables.
\end{restated}

Given a computably enumerable \(W\subseteq\mathbb N\),
choose \(i\) enumerating all \(B(e,v)\) for \(e\in W\)
and \(v\in\mathbb N\). Include a free exponent when
fixing the system for \(C\). For \(r=1,2\), write
\(\mathcal H_{e,r}\) for the equation with input
\(5B(i,B(e,\sum_{j=1}^r z_j^2))+3\).

\begin{restated}{th:dense64}
Choose \(p=2,\ b=1\) in Theorem~\ref{th:quartic64}.
The same finite ring data work for every odd-degree
number field and every index in Definition~\ref{def:tags64}.
For \(e\in\mathbb N\) and either value of \(r\),
\[
             e\in W\quad\Longleftrightarrow\quad
                   \mathcal H_{e,r}(A_K)\ne\varnothing .
\]
In the affirmative case already the \(A_\Q\)-points are
Zariski dense. Every hypersurface is geometrically integral
and rational, with normalisation
\(\mathbb G_m\times\mathbb A^r\). Over an algebraic closure
it admits no nontrivial algebraic action of the additive
group. In particular it has no affine line factor.
\end{restated}

For instance \(e=2,\ z_1=1,\ z_2=0\) gives the inner
code \(11\). The existence proof permits the two
coordinates to range through whole residue classes.
Corollary~\ref{cor:ind64} will rule out every product
of positive-dimensional factors.
\section[Plane quartics with a polynomial input]{Plane quartics with a polynomial input}
\label{sec:quartic64}

We use the coordinates in Definition~\ref{def:quartic64}. Retaining one more term at a cusp will allow
the input itself to be a function.
\begin{theorem}\label{th:quartic64}
Fix integral polynomials \(Q_j(n_1,\ldots,n_m)\)
of degree at most two, \(m\ge1\), and a prime \(p\).
For all number fields \(K\) of degree \(h\) satisfying
\begin{equation}\label{eq:degrees64}
          p\nmid h,\qquad (h\text{ odd}\quad\text{or}\quad 2^{4h}+5^h<73^b) ,
\end{equation}
there are effective rings and a surjection
\[
 \mathcal O_K\subset A_K\subset B_K:=\mathcal O_K[S,1/F(S)]
               \subset K(S),\qquad
 \pi:A_K\longrightarrow\mathcal O_K[1/(2q)].
\]
The data defining them are independent of the input.
The rings are finitely generated over \(\Z\) with constant
ring \(\mathcal O_K\) and fraction field \(K(S)\).
The normalisation of \(A_K\) is \(B_K\), and \(\pi\)
fixes the constants. For every \(z\in A_K\) there is an
effective bijection
\begin{equation}\label{eq:bij64}
 \{n\in\Z^m:n_1=\pi(z),\ Q_j(n)=0\ \text{for all }j\}
       \ \longleftrightarrow\
 \{(x,y)\in A_K^2:P(z,x,y)=0\}.
\end{equation}
In particular the right side is empty if \(\pi(z)\notin\Z\).
At integer inputs all solutions lie in \(A_\Q^2\).
At each such input the curve is absolutely irreducible
of degree four with affine normalisation \(\mathbb G_m\).
It has a point over \(B_\Q\) and none over \(\mathcal O_K\).
\end{theorem}

\begin{example}\label{ex:quartic64}
For \(q=73\) the shifts are \(31,60\). Let the sole relation
be \(n_2^2=n_1\). At the integer input \(z=9\) we will
obtain precisely the two parameters \(gf_1^9 f_2^{\pm3}\).
At \(z=10\) there is no point. The same two counts apply
to all functions with the respective residues under \(\pi\).
The formulas below give the two points themselves.
\end{example}

One may take \(p=2,\ b=1\) over all odd-degree fields.
For a prescribed bound on \(h\), take \(p\) above the bound and choose \(b\)
so that the displayed inequality holds throughout. In the first case the equation
is independent even of the field degree. The usual
representation theorem~\cite{DPR,Mat} supplies a fixed
quadratic system for any computably enumerable subset
of \(\Z\). Indeed replace nonnegative witnesses by sums
of four squares and introduce an integer variable at
each arithmetic operation. This gives a direct polynomial
representation over the ring for every integer input,
without exponentiating it.

\subsection{The parameter on a quartic}

The parametrisation is
\begin{equation}\label{eq:map64}
      X=\frac{t^2(1+ct)}U,\qquad Y=\frac{t^4}U .
\end{equation}
The polynomial before the affine substitution is
\begin{equation}\label{eq:expanded64}
\begin{aligned}
 16X^4+(8c-4)X^3Y-16X^2Y
    +(12c-32c^2)XY^2+(4c^3-8c^4)Y^3+4Y^2 .
\end{aligned}
\end{equation}
For instance reduce the products of \(t^2+ct^3-X(t+2)\)
with \(1,t,t^2,t^3\) using \(t^4=Y(t+2)\) and take their
determinant.

\begin{lemma}\label{lem:parameter64}
Let \(B\) be a normal domain of characteristic zero
with \(73\) a nonunit. For \(z,x,y\in B\) with \(P(z,x,y)=0\)
there is exactly one parameter in the fraction field
giving~\eqref{eq:map64}. It satisfies
\[
          U,\ 16/U\in B,\qquad U\equiv5\bmod qB .
\]
Conversely every unit \(U\) with this residue gives a
solution for each \(z\in B\).
\end{lemma}

\begin{proof}
Reduce the multiplication matrix modulo a maximal ideal
containing \(73\). The common divisor of the two
polynomials has degree one there. In fact \(X,Y\)
are nonzero and \(c=0\), so in the quotient by
both equations \(U\) is invertible and
\(t^2=Y/X,\ U=Y/X^2=5\).
The residue five is indeed a common root.
The matrix thus has rank three, since its cokernel
is this quotient. Over the fraction field it has rank
at least three and determinant zero. The common divisor
is linear there, giving exactly one root \(U\).
The first polynomial is monic with constant term
sixteen. This proves both integrality assertions
by normality. Now \(U\) is invertible modulo \(q\);
the same computation modulo \(qB\) gives \(U=5\)
there, since \(c=qz\) and \(X,Y\) are units modulo
\(q\). The converse follows by computing the coordinates
at that residue and dividing out the two shifts.
\end{proof}

For fixed integer \(z\), the same minor evaluated at
\(U=5\) in the parametrisation is nonzero by reduction
at \(73\). Hence the common divisor is linear over
the function field of the image, even over algebraic
constants. This proves birationality. The three projective
coordinates \(t^2(1+ct),t^4,U\) homogenised to degree
four have no common zero, so a general line pulls back
to a divisor of degree four. Thus the irreducible image
has degree four. Formula~\eqref{eq:expanded64} gives
a nonzero polynomial of that degree vanishing on the
image and proves absolute irreducibility. The monic
equation gives \(U\) and \(1/U\) integral over the
affine coordinate ring over \(\Q\), proving the
normalisation assertion.

\subsection{A subring defined by two coefficients}

Set \(s_i:=4^{i-1}\) and choose a power \(d\) of \(p\)
larger than \(3s_m\). For \(T:=qS\), use
\begin{equation}\label{eq:f64}
\begin{aligned}
  g&:=5+T^d,\qquad J:=g-2,\\
  f_i&:=1+2T^{s_i}J+2J^4T^{d_i-4d},\qquad
  F:=g\prod_{i=1}^m f_i ,
\end{aligned}
\end{equation}
where \(d_i>4d\) are distinct powers of \(p\).
In \(T\) the polynomial \(g\) is Eisenstein at five
and the reciprocal of each \(f_i\) is Eisenstein at
two. The factors are primitive in \(S\) by their
constant and leading coefficients. They remain
irreducible over \(K\), since their degrees are
coprime to \(h\). Explicitly, the degree of a root
over \(\Q\) divides \(h\) times its degree over \(K\).

Let \([T^j]a\) denote the coefficient of \(T^j\) in
a polynomial \(a\), with \([1]a\) its constant term.
For integral \(k,n\) write
\[
             L:=k+4\sum_i n_iT^{s_i}.
\]
There is a rational linear functional \(\lambda_j\)
on polynomials of degree less than \(d\) for which
\(\lambda_j(L^2)=k^2Q_j(n/k)\), interpreted by
homogenisation. Indeed, degrees \(0,s_i,2s_i,s_i+s_l\)
for \(i<l\) recover \(k^2,8kn_i,16n_i^2,32n_i n_l\),
respectively, by base-four expansion.

\begin{definition}\label{def:ring64}
In \(B_K\) take those elements with reduction in
\(K[T]/(J^4)\) of the form
\begin{equation}\label{eq:ring64}
 \gamma+J^2 a+J^3 b',\qquad
 \lambda_j(a)=0\quad\text{for every }j,\qquad
 8[1]b'+4[1]a=q[T]a ,
\end{equation}
where \(\gamma\in K\) and \(a,b'\) have degree less
than \(d\). Denote this set by \(A_K\) and the map
to \(\gamma\) by \(\pi\).
\end{definition}

\begin{lemma}\label{lem:ring64}
The data have the ring properties in Theorem~\ref{th:quartic64}.
One can compute finite systems of algebra generators.
\end{lemma}

\begin{proof}
The factors inverted in \(B_K\) are units modulo \(J^4\)
over \(K\). Monic division by \(J\) makes all four
coefficients unique. The restrictions are linear on
the last two and their products vanish in the quotient,
so \(A_K\) is a subring and \(\pi\) a homomorphism.
Primitivity at every prime of \(\mathcal O_K\) shows
that \(B_K\cap K=\mathcal O_K\), by the multiplicativity
of polynomial content locally. The ideal \(J^4B_K\)
is common to both rings.

Writing \(R:=\mathcal O_K[1/(2q)]\), one has
\[
            B_K/J^4B_K\simeq R[T]/(J^4).
\]
Indeed \(2=g-J\) is a unit in the left quotient.
Also \(J^4\) has constant term \(3^4\) and all
its other coefficients in \(S\) are divisible by
\(q\), making \(q\) a unit. Conversely \(S=T/q\)
on the right and all the factors of \(F\) are units
there. The description shows that \(\pi(A_K)=R\).
The image of \(A_K\) contains the constants of this
quotient, so \(1,T,\ldots,T^{4d-1}\) span \(B_K\)
as an \(A_K\)-module. A remainder in the common
ideal goes into the coefficient of one. The common
ideal also gives equality of fraction fields, and
\(B_K\) is normal as a localisation of a polynomial
ring over \(\mathcal O_K\).

For effectiveness, express products of these module
generators and algebra generators of \(B_K\) in the
span just described. Over the algebra generated by
the resulting coefficients the span is closed under
multiplication and already equals \(B_K\). Adjoin
\(J^4\) times the module generators to those coefficients,
so the resulting algebra contains the common ideal.
Finally lift the generators of \(R\) and an \(R\)-basis
of the allowed coefficient pairs in~\eqref{eq:ring64}.
After clearing denominators this basis is obtained by
Smith reduction over \(\Z\), since the extension to
\(R\) is flat. The quotient description makes all lifts
effective. The resulting algebra has the required image
and contains the kernel, hence equals \(A_K\).
\end{proof}

\subsection{Specialisation at the cusp}

\begin{proof}[Proof of Theorem~\ref{th:quartic64}]
A point in \(A_K^2\) gives the parameter of
Lemma~\ref{lem:parameter64}. Since \(16/U\in B_K\),
factorisation in \(K[S]\) gives
\[
 U=Cg^k\prod_i f_i^{n_i},\qquad
 C,16/C\in\mathcal O_K,\qquad k,n_i\in\Z .
\]
Removing the factors leaves constants in \(B_K\).
Reduction in \(B_K/qB_K=(\mathcal O_K/q\mathcal O_K)[S]\)
gives \(C5^k\equiv5\bmod q\mathcal O_K\). We claim
\(k\ne0\). Otherwise taking the determinant of
multiplication would give \(5^h\equiv\pm2^a\bmod q\)
for \(0\le a\le4h\). When \(h\) is odd this fails
modulo \(73\), where \(-1,2\) are squares and five
is a nonsquare. In the other case of~\eqref{eq:degrees64}
the congruence fails by size.

Write \(u:=C2^k\). Expanding the product to first order,
including negative exponents, gives
\[
            U\equiv u(1+JL/2)\pmod{J^2}.
\]
Here \(L\) is nonzero modulo \(J\) since \(k\ne0\)
and \(\deg L<d\). The first-order coefficient of
\(Y\) vanishes, so
\[
             \frac{(u-2)^3(3u+2)}{u^2}\,\frac{uL}{2}
                         =0\bmod J .
\]
At every prime above three, \(u\) is a unit.
Thus \(u=-2/3\) is impossible. We obtain \(u=2\)
and \(C=2^{1-k}\). Integrality of \(C,16/C\)
gives \(-3\le k\le1\). For these five successive
values the residues of \(2^{1-k}5^k\) modulo \(73\)
are \(34,12,30,2,5\). Hence \(k=1,\ C=1\).
In particular the parameter belongs to \(B_\Q^\times\).

Now
\[
         U-2\equiv JL+J^2M\pmod{J^3}
\]
with \(\deg M\le2s_m\) and \([1]M=0\). In fact the
second-order terms come from either two factors
\(T^{s_i}\) or one such factor and the \(J\) in
\(g=2+J\). No reduction of their coefficients modulo
\(J\) is needed. Substitution in~\eqref{eq:map64} gives
\begin{equation}\label{eq:jets64}
\begin{aligned}
 X&\equiv J^2\frac{L^2}2
    +J^3\left(LM+\left(\frac{q\pi(z)}2-\frac14\right)L^3\right)
                                                     \pmod{J^4},\\
 Y&\equiv0\pmod{J^4}.
\end{aligned}
\end{equation}
All coefficients have degree at most \(3s_m<d\).
Testing \(X,Y\) in the quotient is equivalent to
testing \(x,y\), since the shifts are constant and
the restrictions are homogeneous. For the two
coefficients \(a,b'\) of \(X\) we have
\[
    [1]a=1/2,\qquad [T]a=4n_1,\qquad
    [1]b'=q\pi(z)/2-1/4 .
\]
Consequently the last condition of~\eqref{eq:ring64}
reads \(4q\pi(z)=4qn_1\), and the other conditions
read \(Q_j(n)=0\).

Conversely such a vector gives the unit
\(U=g\prod_i f_i^{n_i}\equiv5\bmod q\). The formulas
give \(x,y\in B_K\) and~\eqref{eq:jets64} puts both
in \(A_K\). The parameter and its exponents are unique
and recoverable by polynomial arithmetic, proving the
bijection. For \(z\in\Z\), every solution obtained in this way
already belongs to \(A_\Q^2\). No constant pair can occur
at such an input, since its recovered parameter would
be constant. Finally \(U=g\) gives a point over \(B_\Q\)
for every integer input.
\end{proof}

In Example~\ref{ex:quartic64}, the condition on \(a\)
is \([T^8]a=2[T]a\), giving \(8n_2^2=8n_1\).
For \(z=9\) the third coefficient has constant term
\(1313/4\). Thus \(8[1]b'+4[1]a=2628=73\cdot36\).
For \(z=10\) the first exponent would be ten and the
second could not be integral.

\section[Integer representatives and higher arities]{Integer representatives and equations in three and four variables}
\label{sec:model64}

For a ring with a map to a larger constant ring,
the inverse image of an integer may contain many
nonconstant functions. We use this freedom in two
ways. First we realise all computably enumerable
relations on a single copy of the integers modulo
an equivalence relation. Then we use the nonconstant
representatives to produce dense sets of solutions.

\begin{definition}\label{def:tags64}
For \(u,v\in\mathbb N\) use the injection
\[
     B(u,v):=(u+v)^2+u .
\]
The integer part of the square root recovers \(u+v\)
since \(0\le u\le u+v\). Iterate this pairing in a fixed
order to encode tuples of a specified arity, using the
identity for one coordinate. Let \(W_i\) be an effective
enumeration of the computably enumerable subsets of
\(\mathbb N\). Define
\[
 \begin{aligned}
 C:=\{0\}&\ \cup\ \{5n+1:n\in\mathbb N\}
       \ \cup\ \{5n+2:n\in\Z\}\\
       &\ \cup\ \{5B(i,n)+3:n\in W_i\}.
 \end{aligned}
\]
Use Theorem~\ref{th:quartic64} with a quadratic system
for \(n_1\in C\), including one unconstrained exponent.
Write \(D(w)\) for the predicate
\(\exists x,y\in A_K\ P(w,x,y)=0\).
\end{definition}

\begin{theorem}\label{th:model64}
In this fixed ring, the three predicates
\[
             D(5w),\qquad D(5w+1),\qquad D(5w+2)
\]
define the inverse images under \(\pi\) of
\(\{0\},\mathbb N,\Z\), respectively.
On representatives of integers the relation \(D(5(u-v))\)
gives equality of their images, and ordinary ring operations
induce integer addition and multiplication. On representatives
of nonnegative integers, every computably enumerable relation
of any fixed arity is defined by a single equation with integer
coefficients and just two further ring variables, of total
degree four in those two variables.
\end{theorem}

\begin{proof}
We have \(D(w)\) precisely for \(\pi(w)\in C\).
If \(5\pi(w)\) is an integer, it is divisible by five
in \(\Z\), since \(\mathcal O_K[1/(2q)]\cap\Q=\Z[1/(2q)]\)
and \(5\nmid2q\). This separates the four residue classes
used above. In particular, the copy of \(\Z\) is the quotient
of \(D(5w+2)\) by the stated equality. For a relation \(R\)
on nonnegative integers take an index \(i\) enumerating
exactly its tuple codes. If \(b(w)\) denotes the iterated
pairing polynomial on the supplied representatives, use
\[
                  P(5B(i,b(w))+3,x,y)=0 .
\]
The pairing is injective on the images and commutes with
\(\pi\). This proves the assertion with the stated domain
restriction. For example, the pair \((2,3)\) has code
\(27\) and \(B(4,27)=965\), so the corresponding query
at index four uses \(4828\). It asks whether \(27\in W_4\).
\end{proof}

\subsection{Varying every coordinate}

For a computably enumerable \(W\subseteq\mathbb N\),
choose an index \(i\) for the set
\(\{B(e,v):e\in W,\ v\in\mathbb N\}\).
For \(r=1,2\) set
\[
   w:=z_1^2+\cdots+z_r^2,\qquad
   D_e(w):=5B(i,B(e,w))+3,\qquad
   \mathcal H_{e,r}:\quad P(D_e(w),x,y)=0 .
\]
There are \(2+r\) ring unknowns. A nontrivial action of
the additive group would exist if a polynomial change of
coordinates made one variable free, by translation in
that coordinate.

\begin{theorem}\label{th:dense64}
Choose \(p=2,\ b=1\) in Theorem~\ref{th:quartic64}.
The same finite ring data work for every odd-degree
number field and every index in Definition~\ref{def:tags64}.
For \(e\in\mathbb N\) and either value of \(r\),
\[
             e\in W\quad\Longleftrightarrow\quad
                   \mathcal H_{e,r}(A_K)\ne\varnothing .
\]
In the affirmative case already the \(A_\Q\)-points are
Zariski dense. Every hypersurface is geometrically integral
and rational, with normalisation
\(\mathbb G_m\times\mathbb A^r\). Over an algebraic closure
it admits no nontrivial algebraic action of the additive
group. In particular it has no affine line factor.
\end{theorem}

\begin{proof}
Write \(w_0:=\sum_j\pi(z_j)^2\).
A solution implies \(D_e(w_0)\in C\), an ordinary integer.
The tag must be three since reduction at five is defined
and \(D_e(w_0)\equiv3\bmod5\).
Thus \(B(i,B(e,w_0))\) equals an ordinary integer
\(B(i',n)\) with \(n\in W_{i'}\). A rational integer
which is a square in an odd-degree field has an integer
square root, since a quadratic subfield is impossible.
Applying this to
\((i+B(e,w_0))^2\) and then to \((e+w_0)^2\) shows
\(B(e,w_0),w_0\in\Z\). The field has a real embedding,
so \(w_0\ge0\). Injectivity twice gives \(i'=i\),
\(n=B(e,w_0)\) and \(e\in W\).

Conversely if \(e\in W\), take all \(z_j\) in the kernel
of \(\pi\) over \(\Q\). Then \(w_0=0\), so an exponent
vector exists. One can keep this vector except for its
free exponent while varying the \(z_j\). The possible
\(U\)'s form an infinite set, as do the choices of each
\(z_j\), since \(J^4 B_\Q\subseteq\ker\pi\). Their
Cartesian product is dense in the parameter space over
\(\Q(S)\).

We justify the geometric assertions. Work over an algebraic
closure \(k\) of \(\Q\). For each tuple \(z_j\) the monic
quartic in \(U\) makes the parametrisation finite, with
\(U^{-1}\) also integral. A resultant zero has a common
root and this root is nonzero. Thus the image is the full
zero set. It is irreducible, and the parametrisation is
birational by the same nonzero minor used in
Lemma~\ref{lem:parameter64}, specialising \(z_j=0\).
The equation has multiplicity one since this specialisation
is an irreducible plane quartic. The source is normal,
giving the asserted normalisation and the density conclusion.

Any additive group action lifts to the normalisation.
Indeed the map from the product of the group and the
normalisation to the hypersurface is dominant, with normal
source, so it factors uniquely through the normalisation.
Uniqueness gives the action identities. The unit \(U\)
is fixed, since a unit of the normalised coordinate ring
with a polynomial group parameter cannot depend on this
parameter.

It remains to see what an action fixing \(U\) can do.
Pass to the generic \(U\) and extend scalars to an algebraic
closure of \(k(U)\). Write \(t=U-2\). The equation
\[
                 s^4/(s+2)=t^4/(t+2)
\]
has four distinct roots, all nonzero, since \(t\) is
transcendental and the rational function is separable.
For any of the other three roots \(s\), equality of the
\(X\)-coordinates amounts, after division by \(Y\), to
\[
   t^{-2}+ct^{-1}=s^{-2}+cs^{-1},
   \qquad\text{that is,}\qquad c=-1/t-1/s.
\]
Thus the locus on this generic fibre of the normalisation
whose points share an image with another normalised point
is precisely the union of three level sets of \(c=qD_e(w)\).
This description uses other points in the full normalisation
over the extended field, allowing their \(U\)-coordinate
to differ. The lifted action preserves this locus and its
complement, by invertibility. Each orbit starting in the
complement therefore has polynomial \(c\)-coordinate
omitting these three values. It is constant, as a nonconstant
polynomial over an algebraically closed field is surjective.
Hence \(w\) is constant there too. For \(r=1\) this fixes
\(z_1\). For \(r=2\) and \(w\ne0\), the two polynomial
coordinates \(z_1\pm\sqrt{-1}z_2\) have constant nonzero
product, so each is constant. The action is trivial on
a dense open set and thus everywhere.
\end{proof}

\begin{corollary}\label{cor:ind64}
Over an algebraic closure every invertible regular
function on \(\mathcal H_{e,r}\) is constant, and the
hypersurface is not a product of two positive-dimensional
varieties.
\end{corollary}

\begin{proof}
On the normalisation a unit has the form \(\lambda U^n\)
with \(\lambda\in k^\times\). Use any of the collisions
in the preceding proof for generic \(t\). Such a collision
exists because \(qD_e(w)\) takes every value over the
algebraically closed extension. If \(n\ne0\) and the
unit descends, then \(s+2=\zeta(t+2)\) for a root of
unity \(\zeta\in k\). Substitution in the equation for
\(s\) gives the polynomial identity
\[
                 (\zeta(t+2)-2)^4=\zeta t^4.
\]
Setting \(t=0\) gives \(\zeta=1\), contrary to \(s\ne t\).

Suppose the hypersurface were \(V_1\times V_2\) with
both factors of positive dimension. They are affine,
being closed slices. The normalisation is then
\(\widetilde V_1\times\widetilde V_2\), since this
map is finite birational and the product of normal
varieties over an algebraically closed field is normal
\cite{Product64}. The unit \(U\) comes from one of the
factors, say the first. Indeed it varies on some slice,
and the restriction to that slice pulled back by the
projection is a nonconstant unit of the product, hence
\(\lambda U^n\) with \(n\ne0\). Thus \(U\) is constant
on each fibre of that projection, since its \(n\)-th
power is constant there and the fibre is irreducible.
In particular every unit on the second normalised
factor is constant, also after extending the algebraically
closed field, by the same description of units on the
product.

Take two points above the same image in the collision
calculation over the algebraic closure of \(k(U)\).
Their first components are different because their
\(U\)'s differ, and those components have the same image
in \(V_1\). Keeping the first components and varying the
second component identically in the two points therefore
gives an entire copy of \(\widetilde V_2\) in the
collision locus at this \(U\).
On that copy \(c\) and hence \(w\) are constant, since
there are only finitely many possible values.
Here \(w\ne0\). In fact \(-1/t-1/s\) cannot be constant,
since then \(s=-t/(1+ct)\) and the equation for \(s\)
would give
\[
             t+2=(1+ct)^3(2+(2c-1)t).
\]
For \(c\ne0\) the right side has degree at least three,
and for \(c=0\) its linear coefficient is \(-1\).
Thus for \(r=1\) the coordinate \(z_1\) is constant,
and for \(r=2\) the two factors of \(w\) are units,
also constant. All normalised coordinates would be
constant on a positive-dimensional slice, a contradiction.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}